\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo,amsmath,amssymb,amsthm,booktabs,array,graphicx}
\usepackage[scaled=.935]{helvet}
\usepackage{enumitem,titlesec,xcolor,fancyhdr,xurl,longtable,calc}
\usepackage[margin=64bp,top=67bp,bottom=65bp,headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{16334A}
\definecolor{sea}{HTML}{006B65}
\definecolor{rust}{HTML}{A3471D}
\definecolor{grey}{HTML}{476174}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdfauthor={Adam Guetz},pdftitle={When Does One Mistake Earn Credit?},pdfsubject={Transport and decision rules for paired binary observations}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=19pt,topsep=4pt,itemsep=3pt}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\color{sea}\thesection}{.66em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{ink}}{\color{sea}\thesubsection}{.6em}{}
\titleformat{\subsubsection}{\sffamily\bfseries\color{sea}}{}{0pt}{}
\titlespacing*{\section}{0pt}{12pt plus 3pt}{6pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt}{3pt}
\titlespacing*{\subsubsection}{0pt}{7pt plus 2pt}{2pt}
\newcommand{\block}[1]{\subsubsection*{#1}}
\newcommand{\captext}[1]{\par{\color{grey}\sffamily\small #1\par}}
\newcommand{\Sec}[1]{Section~\ref{#1}}
\newcommand{\fig}[1]{\par\smallskip\noindent\includegraphics[width=\linewidth]{figures/#1.pdf}\par}
\newtheoremstyle{candidate}{7pt}{5pt}{\normalfont}{}{\sffamily\bfseries\color{sea}}{.}{.5em}{}
\theoremstyle{candidate}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\pp}[1]{[#1]_+}
\newcommand{\cl}[1]{[#1]_0^1}
\newcommand{\E}{\mathbb E}
\renewcommand{\arraystretch}{1.15}
\allowdisplaybreaks[1]
\makeatletter\@beginparpenalty=10000\makeatother
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt plus 2pt}\setlength{\belowdisplayskip}{6pt plus 2pt}}
\title{When Does One Mistake Earn Credit?}
\author{Adam Guetz\thanks{Learned Response Labs.
\href{https://orcid.org/0000-0003-0105-4628}{ORCID 0000-0003-0105-4628}.
\href{mailto:learnedresponselabs@gmail.com}{\texttt{learnedresponselabs@gmail.com}}.
See \hyperref[process]{A note on process} for authorship and review status.}}
\date{December 23, 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\fontsize{23}{27}\selectfont\bfseries\color{ink}\@title\par}
  \vspace{2pt}{\sffamily\color{sea}Transport and decision rules for paired binary observations\par}
  \vspace{5pt}{\large\@author\par}
  {\small\@date\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle\thispagestyle{fancy}

\begin{abstract}
A hidden binary word is read twice, with independent errors. How closely can one
randomized rule, which never sees the word, turn these readings into a pair
of more accurate ones? We measure the error by total variation in the worst case over
words. A matching lower bound comes from a game that pays an observer according to
the number of signs reported and the number wrong. When the target
must report exactly its agreeing positions, every game that attains the bound has a simple form. For each
number of reports there is a single cutoff, and only an answer exactly at the
cutoff can earn a fraction of the prize. We characterize when letting the observer
choose which signs to report can supply this fraction. For any fixed interior
accuracy upgrade, the minimum number of fractional payments for answers containing
mistakes grows linearly in the word length, even with this choice. If the
accuracies may vary with the length, the largest possible saving is half the
length, rounded down. A weighted transportation test gives the entire error curve.
Exact calculations at source accuracy $3/4$ cover lengths one through ten.
\end{abstract}

\section{Which mistakes should earn credit?}\label{intro}
A hidden word is read twice, and every reading of every bit can be wrong. Where the
two readings of a bit agree, we have evidence about it. Where they split, we have
none. At a reading accuracy of $3/4$, an agreeing pair is correct with probability
$9/10$ under the uniform prior, and a split is a fair coin.

Suppose we want records of higher accuracy and have only these. A \emph{simulator}
is a randomized rule that takes two readings at accuracy $p$ and produces a record
meant to look like two readings at accuracy $q$. One rule must serve every hidden
word, and it never sees the word. If only the best guess of each bit mattered, we
could resolve every split by a fair coin. That preserves the guess but erases the
information about which positions to trust. How much harder is it to simulate
records that retain that information?

\block{A game that exposes the simulator}
A lower bound on the error comes from a game. An observer looks at a record and
reports the signs of some positions. The payment lies between zero and one and
depends only on the number $k$ of signs reported and the number $e$ of them that
are wrong. Compare the average payment earned with genuine records of accuracy $q$
to the most that can be earned with records of accuracy $p$. The difference cannot
exceed the simulation error, because an observer with the poorer records could run
the simulator first and then play. When the difference equals the error, no other
game gives a larger one, and we call the game \emph{sharp}.

A perfect answer should pay well and a poor one should pay nothing. The question is
what happens in between. Must a sharp game ever pay a \emph{fraction} of the prize for
an answer that contains a mistake, and if so, how many such fractions does it need?

\block{Six bits}
At six bits, raising the accuracy from $3/4$ to $13/16$ costs about $0.18468$ in
worst-case total variation. If the holder of the better records must
report exactly the agreeing positions, which we call \emph{direct} reporting, the sharp game
is unique. It contains two fractional payments for one mistake. Five
reports earn $1/5$ and six earn $27/38$.

The first fraction has a simple implementation. Check a uniform four of the five
signs and demand perfection. The mistake is invisible with probability $1/5$. No
subset does the same job for $27/38$. Leaving out one sign of six hides the mistake
with probability only $1/6$, and leaving out more would sometimes reward two
mistakes. At seven bits the corresponding six-report credit falls to $3/10$, still
beyond the $1/6$ obtained by one omission.

\block{What the paper shows}
\begin{itemize}
\item \textbf{One cutoff for each report count.} In a sharp game with direct reports,
fewer mistakes than the cutoff earn full credit, more earn nothing, and only the
cutoff itself can earn a fraction.
\item \textbf{Two ways to avoid a fraction.} If a fractional payment for
mistakes can be replaced, it is by checking one sign fewer or by adding one fair guess.
\Sec{replace} gives the exact conditions.
\item \textbf{Many fractions are unavoidable.} At fixed accuracies the number needed
grows in proportion to the length, whether or not observers may choose what to report.
\item \textbf{Choice saves at most half the length.} This much is attained with
accuracies that approach chance as the length grows.
\item \textbf{Exact curves.} From source accuracy $3/4$, the error is given exactly for
every target accuracy at lengths one through ten.
\end{itemize}

\fig{switches}
\captext{Figure 1. Eight bits at source accuracy $3/4$, as the target accuracy varies. The
two step functions count fractional payments for errors with direct reporting and with
subset choice on open intervals. The lower ticks mark 17 changes of reward and 62 changes
of the computed flow basis. Both can change without a change in the count.}

\subsection{Results and conventions}\label{road}
A \emph{witness} is a decision problem whose target advantage equals the best simulation
error. In other words, it is a sharp game. The \emph{target} is the observer with records
of accuracy $q$, and the \emph{source} is the observer with records of accuracy $p$.

We count only rewards strictly between zero and one for an answer containing
at least one wrong sign. Thus a game that pays one for every answer within a
Hamming ball has zero cost by this count. It can still be a powerful test.

The two observers can choose the positions and signs of their answers. There are two
versions of the rules for the target.
\begin{itemize}
\item In a \emph{direct} witness the target must report precisely its agreements.
\item In a \emph{chosen} witness the target too optimizes, and the set of allowed answer
sizes can be restricted.
\end{itemize}
The source always optimizes over the allowed actions. Write $r_n,c_n$ for the respective
minima, with the detailed conventions in \Sec{replace}.

\begin{theorem}[Simulation and decisions]\label{thm:transport}
For fixed $n$ and $1/2<p<1$, the simulation error $D_n(p,q)$ on $p\le q\le1$ is
the maximum of finitely many polynomials of degree at most $2n$. A sharp direct
witness at $p<q<1$ is a staircase in each row. A finite set of weighted cuts
characterizes its sharpness. At a fractional error cell $(k,e)$, subset choice
can replace an explicit payment only by checking $k-1$ signs or adding a fair
guess. The exact tests in \Sec{replace} are sufficient simultaneously.
\end{theorem}

The \emph{staircase} is the single cutoff described above. The two replacements in
the theorem are the four-of-five check of the six-bit example and its counterpart, in which
the observer adds one fair guess and one more mistake is allowed.

\begin{theorem}[Complexity]\label{thm:growth}
For every fixed $1/2<p<q<1$ both $r_n$ and $c_n$ are $\Theta(n)$. At
$p=3/4,\ Q=13/16$, set $a=\log(16/13)/\log(13/9)$. Then
\[
 \liminf_{n\to\infty}\frac{r_n}{n}\ge\frac{11}{40},\qquad
 \liminf_{n\to\infty}\frac{c_n}{n}\ge\frac{a}{2}-\frac9{40}>0.057 .
\]
For every $n\ge1$,
\[
 \max_{1/2<p<q<1}\big(r_n-c_n\big)=\lfloor n/2\rfloor .
\]
Omissions alone attain this maximum. For $n\ge2$ one choice is
$p=1/2+1/(6n)$ and $q=1/2+1/(3n)$.
\end{theorem}

The two parts of Theorem~\ref{thm:growth} concern different limits. The largest saving
permits the accuracies to approach chance as length grows. For a fixed upgrade, an
increasingly large collection of errors requires explicit prices. The bounds need no
monotonicity assumption on the sequence of minimum counts. In fact both counts can
decrease as $n$ increases.

\block{How the paper is organized}
\begin{center}
\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Sections & Question & Outcome\\
\midrule
\ref{model}--\ref{ceiling} & What do sharp games look like, and how is one recognized? & Staircases and cuts in Theorem~\ref{thm:transport}\\
\ref{replace}--\ref{six} & When can choice replace a fraction? & Two replacements in Theorem~\ref{thm:transport}\\
\ref{packing}--\ref{boundary} & How many fractions can choice save? & $\lfloor n/2\rfloor$ in Theorem~\ref{thm:growth}\\
\ref{linear}--\ref{central} & How many are needed at fixed accuracies? & Linear growth in Theorem~\ref{thm:growth}\\
\ref{high}--\ref{pool} & What are the error curves for short words? & Formulas through five bits\\
\ref{indifference}--\ref{single} & Can one fraction be enough? & Lengths four to six\\
\ref{atlas}--\ref{verify} & How are the computed curves checked? & Lengths one through ten\\
\bottomrule
\end{tabular*}
\end{center}
A reader who wants the main idea first can read Sections~\ref{model}, \ref{reduction}
and \ref{replace}, then the six-bit example in \Sec{six}. The one-bit case is worked by
hand in Sections~\ref{model} and \ref{reduction}.

\block{Relation to comparison of experiments}
The exact randomization order goes back to Blackwell \cite{blackwell}.
The one-sided approximation problem is Le Cam deficiency
\cite{lecam,torgersen}. Our normalization is the loss for rewards in $[0,1]$.
Deficiency has also been used to measure what additional independent observations
of the same parameter contribute \cite{helgeland,mammen}. For two hypotheses,
Mu, Pomatto, Strack and Tamuz \cite{mu} characterize generic dominance between
many repetitions of two experiments. Here the number of readings stays at two,
their accuracy rises and the unknown word has $2^n$ values.

\block{Earlier results for this model}
Four earlier papers study the upgrade from $3/4$ to $13/16$ when each split is disclosed with some
probability $r$ \cite{partial,rare,fivesites,onebit}. At $r=1$ their experiment is the one used here,
because the order of the two readings in a split is a fair coin whatever the word is. Three of our
starting points are already there. The three lower bounds in \Sec{high} also use earlier tests, as
detailed there.
\begin{itemize}
\item \textbf{The reduction to counts.} For every upgrade, Theorem 7 of \cite{partial} computes the error
from the numbers of agreements alone and gives an optimal reward with one cutoff in each row. Lemma 2 of
\cite{fivesites} has such a reward when communication is limited.
\item \textbf{Five lengths at one upgrade.} The errors at $q=13/16$ for one to five bits are
in \cite{partial} and in the table after Theorem 1 of \cite{fivesites}. The first also has
sharp rewards for them, paying $1/4$ for one mistake at four bits and $9/37$ at five.
\item \textbf{The task with hidden splits.} Section 8 and Appendix B of \cite{partial} give its error at
every length for every upgrade. By Theorem 3 there, at $q=13/16$ full disclosure first costs more at
three bits.
\end{itemize}
The papers \cite{rare,fivesites,onebit} mainly price communication between positions that must each
produce their own output. Here one rule reads the whole record. We ask what \emph{every} sharp game with
direct reports looks like, how to recognize one, how many fractional payments it needs, and how the
error varies with the target accuracy.

\section{The observation model and a count kernel}\label{model}
This section fixes the experiment and its notation. It then describes simulators that make
only one real decision, namely how many agreements to show. \Sec{reduction} explains why no
other simulator does better.

\block{The experiment}
Write $P_v^\omega$ for the law of all $2n$ readings of word $\omega\in\{0,1\}^n$ at accuracy $v$.
Each reading equals its true bit with probability $v$, independently conditional on $\omega$. A
single Markov kernel $K$ may use the whole ordered record and private randomness. It never sees
$\omega$. Define
\[
 D_n(p,q)=\min_K\max_\omega\TV(P_q^\omega,P_p^\omega K),
 \qquad \TV(\mu,\mu')=\tfrac12\sum_y |\mu(y)-\mu'(y)|.
\]
Assume $1/2<p<q<1$ unless stated otherwise. Use the uniform prior for decision bounds. The
posteriors are independent across bits.

The two readings of a bit form an \emph{agreement} if they are equal and a \emph{split} if they
are not. The record of which positions agree is given by the \emph{flags}. We speak of the value of a
bit as its \emph{sign}. A sign taken from an agreement is \emph{reliable} and a guessed sign is
\emph{fair}. An observer with no agreements is \emph{blind}. Put
\[
 A_v=v^2+(1-v)^2,\quad h_v=v^2/A_v,\quad
 \rho_v=((1-v)/v)^2,\quad \pi_v(k)=\binom nk A_v^k(1-A_v)^{n-k}.
\]
There are $k$ agreements with probability $\pi_v(k)$. An agreement is correct with probability
$h_v$. A split is fair. The joint mass of $k$ agreements with $e$ wrong is
\[
 T_{ke}(v)=\binom nk\binom ke\,2^{n-k}v^{n+k-2e}(1-v)^{n-k+2e}.
\]

\begin{center}
\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Symbol & Meaning & Introduced\\
\midrule
$A_v$ & probability that the two readings of a bit agree & here\\
$h_v$ & probability that an agreement is correct & here\\
$\rho_v$ & odds that an agreement is wrong, $(1-h_v)/h_v$ & here\\
$\pi_v(k)$ & probability of exactly $k$ agreements & here\\
$T_{ke}(v)$ & probability of $k$ agreements with $e$ of them wrong & here\\
$W_k(v)$ & as for $T_{k0}(v)$, with every split also guessed correctly & here\\
$x_{jk}$ & mass sent from $j$ source agreements to $k$ simulated ones & here\\
$S_{ke}$ & simulated mass with $k$ agreements, $e$ of them wrong & here\\
$a_{ke}$, $H_k$ & payment for $k$ reports with $e$ wrong, and its sum over $e$ & \Sec{reduction}\\
$u_j$ & best expected payment to a source with $j$ agreements & \Sec{reduction}\\
$X$, $R$, $b$ & constants of the likelihood ratio between $q$ and $p$ & \Sec{ceiling}\\
$r_n$, $c_n$ & fewest fractional error payments, direct and chosen & \Sec{replace}\\
\bottomrule
\end{tabular*}
\end{center}

\block{What a weight means}
\[
 \boxed{W_k(v)=2^{-(n-k)}T_{k0}(v)=\binom nk v^{n+k}(1-v)^{n-k}.}
\]
This is the probability of $k$ agreements \emph{and a correct whole word after guessing every
split fairly}. With three agreements in five bits, two guesses still have to succeed. Thus
$W_3=T_{30}/4$. Summing over $k$ gives $v^n$. The probability of the count alone is $\pi_v(k)$.

Weights are convenient later because turning a split into a guessed agreement does not change
them. If we describe a transfer by its weight, the input row has budget $W_j(p)$ and the
conditional transition probability is that transfer divided by $W_j(p)$. The equivalent rule in
ordinary mass units follows.

\block{A kernel specified by one flow matrix}
Let $x_{jk}\ge0$ have row sums $\pi_p(j)$. Given $j$ source agreements, choose $k$ with
probability $x_{jk}/\pi_p(j)$.
\begin{itemize}
\item If $k\le j$, keep a uniform $k$-subset of the agreements.
\item If $k>j$, keep all $j$ and fill $k-j$ uniformly chosen splits with independent fair signs.
\end{itemize}
Double the chosen signs and give every remaining split independent fair order.

Let $B_{jke}$ be the probability of $e$ errors in this output conditional on $j,k$. Its law is the
sum of independent variables
\[
 \Bin(\min(j,k),1-h_p)+\Bin(\pp{k-j},1/2).
\]
The first term counts mistakes among the kept agreements and the second counts mistakes among the
guesses. Write $S_{ke}=\sum_jx_{jk}B_{jke}$ and $T_{ke}=T_{ke}(q)$. Permutations, sign flips and
swaps of the two readings give the same TV for every word, with uniform mass within each $(k,e)$
class for that word. Thus this kernel costs $\sum_{k,e}\pp{T_{ke}-S_{ke}}$.

\block{One bit by hand}
Take $n=1$, $p=3/4$ and $q=13/16$. The source splits with probability $3/8$ and the target with
probability $39/128$. Keep every agreement. Keep a split with probability $13/16$, and otherwise
turn it into an agreement with a fair sign. Splits then have the right probability.
\begin{center}
\small\begin{tabular*}{.9\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Output & Target & Simulated & Target minus simulated\\
\midrule
Agreement, correct & $169/256$ & $153/256$ & $\phantom{-}1/16$\\
Agreement, wrong & $9/256$ & $25/256$ & $-1/16$\\
Split & $78/256$ & $78/256$ & $\phantom{-}0$\\
\bottomrule
\end{tabular*}
\end{center}
The simulator costs $1/16$, which is $q-p$. The end of \Sec{reduction} gives a game showing that
nothing cheaper exists.

\section{The decision dual and the shape of a sharp reward}\label{reduction}
There are three steps. First, the count kernels of \Sec{model} are as good as any simulator. Second,
finding the best one is a finite linear program whose dual is a game. Third, the optimal payments
in that game have one cutoff in each row.

\block{The odds inequality}
Fix the number $k$ of signs shown. A kept agreement is wrong with odds $\rho_p$ and a guess with
odds one. For a sum of $k$ independent error indicators with odds at least $\rho_p$, its masses
$f_e$ satisfy
\[
 (e+1)f_{e+1}\ \ge\ (k-e)\rho_p f_e .
\]
Indeed, add one wrong sign to each error set of size $e$. Each larger set is counted $e+1$ times.
We call this the \emph{odds inequality}.

The inequality survives mixing, whereas the target has equality with $\rho_q<\rho_p$. For each
used count $k$, $S_{ke}/T_{ke}$ strictly increases with $e$. Call a cell $(k,e)$ a \emph{deficit}
if the target has more mass there than the simulator, and a \emph{surplus} if it has less.
Positive deficits therefore form an initial segment. They sit at the smallest error counts.

\block{Count kernels are enough}
For an arbitrary kernel take the joint masses $x_{jk}$ of input and output counts under the
uniform prior, and compare it with the count kernel that has the same masses. Conditional on any
input record, choosing the $k$ most reliable signs with their posterior modes maximizes the
probability of at most $t$ errors for every $t$. This follows by coupling independent error
indicators.

Test the original kernel on the positive initial segments of the count kernel in \Sec{model}. Its
average deficit there is at least the count kernel's TV. For the worst word it costs at least this
average. This is the case of full disclosure in \cite[Theorem 7]{partial}.

\block{Decision dual}
A signed subset specifies positions and guessed signs. Under the uniform prior a direct decision
pays $a_{ke}$ for $k$ signs with $e$ mistakes. The target reports all agreements. The source may
choose any signed subset. For any such reward in $[0,1]$, the target score minus the best source
score is at most $D_n$. Indeed, the source can simulate the target record and then use its
decision rule. This costs at most the worst-word TV in expected reward.

The best count kernel minimizes $\sum d_{ke}$ over the row supplies and $S+d-s=T$ with
$x,d,s\ge0$. Here $d$ denotes positive deficits and $s$ the excess masses. Finite linear
programming duality gives
\[
 \boxed{D_n(p,q)=\max_{a,u}\left\{\sum_{k,e}T_{ke}a_{ke}-\sum_j\pi_p(j)u_j\right\}},
 \qquad 0\le a_{ke}\le1,\quad u_j\ge\sum_e B_{jke}a_{ke}\quad(\text{all }j,k).
\]
At an optimum $u_j$ is the largest right side. It is the best expected payment available to a
source with $j$ agreements. The first sum is the target's score and the second is the source's.

Complementary slackness forces $a=1$ on deficits and $a=0$ on surpluses for \emph{any} optimal
flow. Two consequences follow.
\begin{itemize}
\item Every count is used. An unused one would pay one throughout, giving the source value one,
whereas guessing a whole word gives $D_n\ge q^n-p^n>0$.
\item A used row cannot pay zero throughout since some positive payment is available and posterior
errors have full support.
\end{itemize}

\block{Every sharp direct table is a staircase}
With $\cl{z}=\min(1,\max(0,z))$, the strict ratio comparison gives
\[
 a_{ke}=\cl{H_k-e},\qquad H_k=\sum_{e=0}^k a_{ke},\qquad 0<H_k<k+1 .
\]
We call $H_k$ the \emph{height} of row $k$, and one number now describes the whole row. For example,
$H_5=6/5$ means that five reports earn one when all are right, $1/5$ with one mistake and nothing
with more. A row with integer height is called \emph{integral}. It has no fractional payment.
That \emph{some} optimal reward has a single cutoff in each row is part of
\cite[Theorem 7]{partial}. Here the form is forced on every sharp direct table.

Thus the source maximum really does range over every signed subset, since better signs help.
Honest target reporting of all agreements is optimal. Any improvement would yield a decision
advantage above $D_n$, impossible since a reward in $[0,1]$ changes by at most TV. Conversely any
sharp direct table is dual optimal, even if initially allowed arbitrary entries, since its source
maximum dominates the displayed one.

At a fractional cell the simulator must match the target exactly, and this equality is compulsory
even before averaging over words. Equality in the decision bound requires equality in the TV test
for every word of positive prior mass. The reward must be one on every raw output deficit and zero
on every raw output surplus.

\block{One bit, continued}
In the one-bit example pay one for a correct sign, nothing for a wrong one and $1/2$ for reporting
nothing, which we call \emph{silence}. The heights are $H_0=1/2$ and $H_1=1$. The target scores $169/256+39/256=13/16$. The source
earns $9/10$ on an agreement and $1/2$ on a split whether or not it guesses, which averages to
$3/4$. The difference is $1/16$, equal to the cost of the simulator in \Sec{model}. Both are
therefore optimal.

\section{A weighted transport test}\label{cuts}
How can one tell whether a given staircase is sharp? The source must be able to split its supply
among its best actions so that every fractional cell is matched. This section turns that into a
finite list of linear inequalities. It begins with a restriction on neighboring rows.

\block{Neighboring heights}
Two neighboring heights satisfy
\[
                     0<H_{k+1}-H_k<1.
\]
Otherwise honest reporting could be improved. If $H_{k+1}\le H_k$, dropping a uniformly chosen sign
improves the target decision at $k+1$. If $H_{k+1}\ge H_k+1$, adding a fair guess improves it at $k$.

In each case the improvement is pointwise weak and strict for some error count of positive
probability. Write $a_k(e)=a_{ke}$. In the first case $a_k(e)\ge a_{k+1}(e)$ and a dropped error
helps further. In the second $a_{k+1}(e+1)\ge a_k(e)$ and a correct guess helps further. Strictness
follows since the rows of positive size are nonconstant and both posterior outcomes are possible. In
particular, integer heights cannot be adjacent.

\block{A transport criterion}
Take a staircase with these bounds. Keep the edges $k\in E_j$ maximizing $\sum_e B_{jke}a_{ke}$
for each $j$. These are the best answers for a source with $j$ agreements. A flow with the
prescribed supplies on these edges witnesses sharpness exactly when it satisfies the following
demands.
\[
 \begin{array}{lll}
 H_k=t+f,\quad 0<f<1 & S_{k,t}=T_{k,t} & \text{one equality},\\[2pt]
 H_k=t+1,\quad t\in\mathbb Z & S_{k,t}\le T_{k,t},\quad S_{k,t+1}\ge T_{k,t+1}
 &\text{two bounds}.
 \end{array}
\]
Here $t$ is integral in both lines. The first line says that a fractional cell is matched. The
second says that an integral row changes from deficit to surplus at its cutoff. The odds inequality
propagates these comparisons to every other cell. These are precisely the conditions for equality
between the decision gain and the flow cost.

\block{Cuts with prices on the demands}
Put a price $y_{ke}$ on each listed cell, unrestricted at an equality, nonpositive at an upper
bound on $S$ and nonnegative at a lower bound. Set the others to zero. The exact feasibility test
is
\[
 \boxed{\displaystyle
 \sum_{k,e}y_{ke}T_{ke}\le\sum_j\pi_p(j)\max_{k\in E_j}\sum_e y_{ke}B_{jke}
 \quad\text{for every such }y .}
\]
The right side is the maximum over independent allocations of each supply. Each such inequality is
a \emph{cut}. One that fails shows that no flow exists.

To see that these inequalities suffice, note that the attainable vectors $S$ form a compact convex
set. Add the slack cone for $T-S$ to it. This sum is closed. If it misses $T$, a separating linear
functional has exactly the price signs above and violates the test. The converse follows by
multiplication.

Finitely many prices are enough. By homogeneity restrict prices to the unit cube in absolute value.
Subdivide it by a maximizing edge per row. The test is linear on each resulting polytope, so only
finitely many vertices are needed. The weights matter here. One unit of supply contributes different
amounts to different error demands. A count of neighboring edges alone would miss those
coefficients.

\block{Two separating prices}
As an example, take the middle five-bit rule in \Sec{five}, where $C$ and $t$ are defined. Price
each equality $(k,0)$ for $0\le k\le3$ at $2^{k-5}$, except take $y_{00}= (45/37)2^{-5}$. Price
$(5,1)$ at $9/37$ and set all other prices to zero. At count zero, keeping silence ties going to
five. At count one, keeping one ties going to five. Thus the right side can be computed with the
diagonal allocation. The slack is $C$.

For the other endpoint use $y_{00}=-5/32$ and $y_{51}=-1$ alone. The diagonal still maximizes and
the slack is $37t/9$. Thus the two boundaries are genuine cuts.

\section{The majority ceiling}\label{ceiling}
How generous can a sharp game be? This section bounds every height by that of the majority rule.
It follows that a fractional error payment never sits at an answer that is entirely wrong. The
argument shows that some input must keep its whole supply in place, which limits the height of its
row.

\block{The majority rule}
The majority rule pays one if more signs are right than wrong, half at a tie (including silence),
and zero otherwise. Its heights are $(k+1)/2$. Under either accuracy the best action is to report
all agreements.

Indeed, among reliable signs, adding one to an even count strictly improves the majority score and
adding one to an odd count preserves it. In the first case the extra sign only affects ties,
winning with probability $h_v>1/2$. For the second, uniformly deleting one sign from an even count
reproduces fair tie breaking.

Adding fair signs to the available agreements cannot help. Every positive margin among $j>0$
agreements is more probable than its negative. At opposite margins, after symmetric noise, the two
conditional credits sum to one. Moving any credit away from the positive margin thus decreases the
average. At positive odd $j$ any added noise hurts strictly. At positive even $j$ one fair sign
preserves the value and two or more hurt strictly.

\block{When all supply must stay put}
For a sharp direct table, the best source score $u_i$ increases weakly in $i$. The score for size
$k$ increases strictly until $i=k$ and then stays constant. This uses full support and nonconstant
decreasing rewards at positive sizes.

Let $s$ be the first index attaining a value of $u$. No smaller action can maximize at $s$, since
its score would already have been attained earlier. If $u_s=u_{s+1}$, no larger action can maximize
there either, since its score would still increase. More generally, whenever all larger actions
lose there, the whole supply stays at $s$.

In this case, put $\ell=\lceil H_s\rceil-1$ and define
\[
 X=\frac{q(1-p)}{p(1-q)},\quad R=\left(\frac{q(1-q)}{p(1-p)}\right)^n,\quad
 b=-\log_X R\in(0,n),\qquad
 \frac{T_{ke}(q)}{T_{ke}(p)}=X^{k-2e-b}.
\]
The last formula says that a cell gains mass when the accuracy rises exactly when its margin $k-2e$
exceeds $b$. Because $a_{s\ell}>0$, we must have $T_{s\ell}(p)\le S_{s\ell}\le T_{s\ell}(q)$. Thus
$s-2\ell\ge b$ and $H_s\le(s+1)/2$.

In particular $s=0$ cannot keep all its supply. Hence $u_1>u_0$ and only input zero feeds output
zero. Its outgoing mass to positive counts is exactly $(1-R)\pi_p(0)$, since silence is a
fractional cell.

\block{No sharp row exceeds majority}
Suppose $m$ is the largest index with $H_m>(m+1)/2$. On input $m$ this row strictly beats the
optimal majority score. All larger actions lose since their rows are bounded by majority.

Let $s\le m$ be the first index with $u_s=u_m$. If $s<m$, the flat step at $s$ forces retention. If
$s=m$, all larger actions lose. Either way $s$ retains its supply. Its score is bounded by
majority at $s$, hence by majority at $m$, a contradiction. Therefore
\[
                  \boxed{H_k\le(k+1)/2\quad\text{for every }k.}
\]
A fractional error payment must therefore lie strictly between zero and $k$ mistakes.

\block{The uninformative source}
For $p=1/2$ the reduction and price test still work. Every action is blind. Every used row
therefore has the same blind value $u$. If $u>1/2$, each height exceeds the majority height, so
each cell $e=\lceil k/2\rceil$ pays positively. There $T_{ke}(q)<T_{ke}(p)$, forcing every output
count mass to be strictly less than $\pi_p(k)$ since the conditional simulated signs are fair.
This is impossible. Thus the same majority ceiling holds. The strict increases of source scores
used in Sections~\ref{packing}--\ref{saving} concern $p>1/2$.

\section{Which payments can a subset replace?}\label{replace}
This section states the rule for removing fractional payments when the target may choose what to
report. There are only two moves, omitting one sign and guessing one more.

\block{Direct and chosen witnesses}
A \emph{direct} witness evaluates the target's actual agreements. The source always optimizes over
every permitted signed subset. A \emph{chosen} witness lets both observers optimize. Use one
nominal reward row for each permitted size, nonincreasing in mistakes and bounded by $[0,1]$.
Omitting a row removes that action. Subset choice may include signs guessed on splits. Both
observers can randomize.

Define $r_n$ and $c_n$ by minimizing, among sharp direct and chosen witnesses respectively, the
number of entries
\[
                     e>0,\qquad 0<a_{ke}<1 .
\]
This counts explicit payments. Unit credit for mistakes and fractional credit for perfect reports
are allowed without charge. We call a row \emph{charged} if it contains a counted entry. A charged
direct row has $H_k=e+f$, with $1\le e<k$ by \Sec{ceiling} and $0<f<1$.

\block{Exact replacement rule}
For a fixed sharp direct table, remove every charged row meeting one of the following tests.
Minimize the remaining count over sharp tables to obtain $c_n$.
\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Operation on $k$ signs & Credit & Condition on the neighboring height\\
\midrule
Omit one uniformly & $e/k$ & $H_{k-1}=e$\\
Guess one more & $1/2$ & $H_{k+1}=e+1$\\
\bottomrule
\end{tabular*}
\end{center}
The proposed credit must equal $f$ and the indicated neighbor must exist. In the six-bit example
$k=5$, $e=1$ and $f=1/5$. Since $H_4=1$, the first test applies.

If the target can only omit, keep the first test. The source still has every permitted action.
Random subset choice can save two payments with a single integral row.

\block{From a chosen game back to a direct table}
The rest of this section and \Sec{vertices} justify the rule. At each target count $k$ choose one
optimal size $m$. Use the best available signs and randomize symmetrically. Averaging its nominal
reward conditional on the actual $k,e$ gives an effective direct row. The target achieves the
original score. The source can implement any direct action followed by this same operation, so the
effective source maximum cannot increase. Sharpness forces equality, and
Sections~\ref{reduction}--\ref{ceiling} apply to the effective table.

Suppose the nominal row at $m$ used this way is itself a staircase. At count $m$ the effective row
must dominate it pointwise. Indeed, staircases are totally ordered and the target can use its $m$
signs directly. Strict domination would improve the decision at $k$ by first forming the $m$ signs
and then applying the effective rule for $m$. All error counts have positive probability. Thus
this nominal row equals the effective row at $m$.

This step matters because a nominal reward can in principle be arbitrary within the stated
monotonicity constraint. The neighboring row needed to replace a charged entry turns out to be an
integral staircase, so it is completely determined by the effective table.

\section{Locality and minimization over the optimal face}\label{vertices}
Two points remain from \Sec{replace}. Only the sizes $k-1$, $k$ and $k+1$ can produce a charged row,
and the minimum can be found by checking finitely many tables.

\block{Only neighboring sizes help}
For $1\le e<k$, the effective row pays one at $e-1$ and zero at $e+1$. A single nominal mistake
count cannot occur with positive probability in both cases. Omitting two or more signs would allow
the two extra errors to fall on omitted signs. Guessing two or more would allow two guess errors
to offset them. This leaves $m=k,k-1,k+1$.

In fact, from an arbitrary reward $g$ on $m$ signs, the effective value at $k,e$ is
\[
 \sum_i\frac{\binom{e}{i}\binom{k-e}{m-i}}{\binom{k}{m}}g_i\quad (m\le k),\qquad
 \sum_i 2^{k-m}\binom{m-k}{i} g_{e+i}\quad (m\ge k).
\]
\begin{itemize}
\item At $m=k$ the nominal row itself pays the fraction.
\item At $k-1$ its entries must be one through $e-1$ and zero from $e$ on. With $e$ actual mistakes
the chance of omitting a mistake is $e/k$.
\item At $k+1$ the row must pay one through $e$ and zero from $e+1$ on. A fresh guess then gives
$1/2$.
\end{itemize}
These are staircases, so the domination argument in \Sec{replace} applies.

\block{Simultaneous implementation}
Each replacement ends at a row with integer height. These rows can be retained at no cost. Each
charged index that fails the tests requires its own explicit fractional entry.

Conversely, retain the unremoved rows and apply the stated substitutions. The target reproduces
the direct score. The source has a subset of its original actions. The decision bound forces
equality. This proves the minimum rule.

\block{Finite search, including transitions}
The dual polytope with $u_j\le1$ is fixed as $q$ varies. Each vertex contributes a polynomial in
$q$ of degree at most $2n$, and $D_n$ is their maximum. Each table's sharpness set is a finite
union of intervals and points by \Sec{cuts}. For rational $p$ the boundaries are algebraic.
Feasible bases supply polynomial flows on a finite refinement.

For either minimum it suffices to check optimal vertices. The reason is that mixing sharp tables
cannot remove a charge. A fractional entry in a positive-weight component stays fractional in a
convex combination.

It remains to see that mixing cannot create a new saving. A substitution in the combination ties
honest reporting at that target count. Every component has nonnegative honest advantage, so every
component also ties. Composing that component with the substitution at this count gives a sharp
direct table, hence a staircase. The source can perform the substituted action itself. At this
target count the new conditional score equals the original, so the two rows coincide. Thus any
charged entry saved in the mixture is saved in each component where charged.

The same conclusion holds for a face present at only one accuracy. This proves
Theorem~\ref{thm:transport}. The minima are piecewise constant. At the \emph{joins}, the accuracies
where two pieces meet, their values are obtained by checking all optimal vertices there.

\block{The remaining accuracies}
At $p=1/2$ the common blind value reduces the search to one variable. At each possible $u$ the
staircase in row $k$ is uniquely set by $\sum_e 2^{-k}\binom ke a_{ke}=u$. The objective is linear
between the finitely many fair binomial cumulative probabilities, so test those endpoints. For
$1/2\le q<p$, flip each reading independently with probability $(p-q)/(2p-1)$. This gives zero
cost and a constant witness.

\section{Why one payment disappears at six bits}\label{six}
We now return to the example of the introduction and give its simulator and its game in full.
Set $p=3/4,\ Q=13/16$. At six bits and $q=Q$ the unique sharp direct heights are
\[
 (25/304,\ 11/76,\ 1/4,\ 1/2,\ 1,\ 6/5,\ 65/38).
\]
The fractional mistakes are $(5,1)$ and $(6,1)$. The first can use four signs. The second pays
$27/38$, which cannot come from the five-sign row. Hence $(r_6,c_6)=(2,1)$.

\block{A six-bit simulator in ordinary probabilities}
Each line lists the possible output counts given the input count. Divide the numerators by the
denominator. Use the sampling rule in \Sec{model}. For example, an input with six agreements is
left alone, and one with no agreements is either left alone or completed by six guesses.
\begin{center}
\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clrl@{}}
\toprule
$j$ & Counts & Denominator & Numerators in order\\
\midrule
0 & 0, 6 & 16777216 & 4826809, 11950407\\
1 & 1, 6 & 150994944 & 62748517, 88246427\\
2 & 2, 3, 6 & 25820135424 & 15498883699, 7393814169, 2927437556\\
3 & 3, 4 & 929524875264 & 739397624827, 190127250437\\
4 & 4 & 1 & 1\\
5 & 4, 5 & 12230590464 & 1626091091, 10604499373\\
6 & 6 & 1 & 1\\
\bottomrule
\end{tabular*}
\end{center}
The source and target scores are $5178087/9961472$ and $470955697632953/668503069687808$. Their difference is
\[
 D_6(3/4,Q)=123460161369785/668503069687808.
\]
Only $(4,0),(5,0),(6,0)$ have positive deficits. In this order they are
\[
 \frac{1285695626985}{83562883710976},\qquad
 \frac{1049845437927}{8796093022208},\qquad
 \frac{33386343071453}{668503069687808}.
\]
Their shares are $8.33\%,64.63\%,27.04\%$. Every optimum must match the six
fractional cells $(0,0)$, $(1,0)$, $(2,0)$, $(3,0)$, $(5,1)$ and $(6,1)$ at each truth
and each ordered output. Otherwise the prior average would be strictly suboptimal.

\block{Seven and eight bits}
At seven bits and $Q$, the last three heights are $1,13/10,22/13$. The two error payments
$3/10,9/13$ both survive. At eight bits and $Q$ the last three heights are $1,8/5,2$. A unit
payment at $(8,1)$ is free. The counts fall to $(1,1)$.

At eight bits and $q=151/200$, the last four heights are $1,3/2,2,9/4$. Here both moves of
\Sec{replace} appear, and they use the same row. Check seven signs with at most one error. From six,
guess one to give $1/2$ credit on one mistake. From eight, omit one to give $2/8$ on two mistakes.
The counts are two direct, one with omissions alone, and zero with free subset choice.

These assertions use the unique open-interval tables verified in
Sections~\ref{atlas}--\ref{verify}. In particular the eight-bit example persists on the entire
first open reward interval, ending near $0.757130845045$.

\section{Two consecutive replacements}\label{packing}
Sections~\ref{packing} and \ref{saving} bound the number of payments that choice can save. Every
saved row leans on an integral neighbor. If savings never occurred in two consecutive rows, at most
about half of the rows could be saved. The work lies in controlling consecutive pairs, and this
section shows how restricted they are.

Use $b,X,R$ from \Sec{ceiling}. Call a charged row \emph{saved} if a test in \Sec{replace} replaces
it. For an integral row $H_m=r$ define its integer distance from majority, in half units, by
$d_m=m+1-2r\ge0$. Put $\delta=\lceil b\rceil-1$ through \Sec{saving}.

\block{Omission requires $d_m\ge \delta$}
First note a consequence of \Sec{ceiling}. Whenever all actions larger than $m$ lose at input $m$,
or $u_m=u_{m+1}$, take $s\le m$ first attaining $u_m$. Then $s$ keeps all supply and $\ell=\lceil
H_s\rceil-1\le(s-b)/2$. No threshold allowing $t>(m-b)/2$ errors on $m$ reliable signs can pay one
through $t$ in a sharp table. It would beat $u_s$ if $m>s$.

In fact, adding two reliable signs and allowing one extra mistake improves success whenever
$\ell<s/2$. With $f$ the old error law the gain is $h_p^2 f_{\ell+1}-(1-h_p)^2 f_\ell>0$. Repeat,
allowing another error if one sign remains. For $m=s$ the claim holds directly.

Now suppose that $m+1$ can be replaced by omitting a sign. Its effective reward comes from the
integral row $m$. Input $0<i<m+1$ cannot feed it. Directly selecting the best $m$ signs avoids a
positive chance of losing a reliable sign. Any supply from $i\ge m+1$ gives $u_m=u_{m+1}$, since the
action at $i$ has the same score as $m$ reliable signs.

It remains to consider supply from input zero. Then row $m$ wins blindly. Against any larger row,
average the extra fair guesses to get a reward on $m$ signs. The pure row minus this reward is
nonnegative through $r-1$ and nonpositive afterwards. It cannot vanish identically, since the
guessed error counts overlap at the cutoff. Changing the $m$ signs from fair to reliable reweights
by the strictly decreasing factor $(2h_p)^m\rho_p^e$, so the pure row beats every larger action at
input $m$.

In both cases $m-2(r-1)\ge b$, as required.

\block{The first restriction on consecutive savings}
If $m+1,m+2$ are saved, $m$ and $m+3$ must be integral. The first operation is omission, the
second a guess. Thus the four heights are
\[
               r,\quad r+r/(m+1),\quad r+1/2,\quad r+1.
\]
Indeed, the middle increment is strictly between zero and one, and $r/(m+1)\le1/2$.

Put $k=m+2$. Compare row $k$ with keeping a uniform $m$ of those signs. For error law $f$ on $k$
signs the score difference is
\[
 \alpha f_r-\gamma f_{r+1},\qquad
 \alpha=\frac{(k-r)(k-r-1)}{k(k-1)}-\frac12,\qquad
 \gamma=\frac{r(r+1)}{k(k-1)} .
\]
Only errors $r$ and $r+1$ contribute. With $r$ errors the omitted pair must contain at least one
of them. With $r+1$ it must contain two. Since $k$ is used and both probabilities are positive,
$\alpha>0$, equivalently $d_m(d_m+1)>2r^2$. Thus $d_m\ge2$ and $d_m=2$ requires $(m,r)=(3,1)$.

\section{A bound on the number of replacements}\label{saving}
We first pin down $d_m$ for a consecutive pair to one of two values, and then count.

\block{All supply at $k$ stays there}
In the consecutive case in \Sec{packing}, $f_{r+1}/f_r$ is smallest at input $k$ and strictly
larger at smaller inputs by the odds inequality. For a mixed set of signs, some extension of an
$r$-error set uses a fair sign, making the inequality strict. Therefore $k$ reliable signs weakly
beat $m$ reliable signs.

If strictly better, no input $i\ge k$ uses $k-1$, which is equivalent there to $m$. In case of
equality, no input below $k$ uses $k$, and inputs above $k$ prefer $k+1$ to $k$ because they have a
reliable extra sign. The fractional cell $(k,r)$ requires
\[
 T_{kr}(q)/T_{kr}(p)=X^{d_m+1-b}\ge1.
\]
Thus input $k$ must spend its entire supply on $k$ and larger inputs still prefer $k+1$ to $m$.

\block{A second restriction from the incoming mass}
Only $k-1$ and zero can feed $k-1$. Input zero has at most $(1-R)\pi_p(0)$ left after matching
silence. The entire $k-1$ supply contributes at most $T_{k-1,r}(p)$. From zero only the fraction
$\binom{k-1}{r}2^{-(k-1)}$ of the remaining mass can land in the required error class. Dividing by
$T_{k-1,r}(p)$ yields
\[
 X^{d_m-b}\le1+(1-R)\frac{((1-p)/p)^{d_m}}{\binom n{k-1}}
 \le 1+(1-R)/n<X .
\]
The last step uses $1-R\le b\log X$ and $b<n$. Thus $\delta\le d_m\le \delta+1$ in the consecutive
case.

\block{Count the replacements}
Assign one operation to each saved row. Let $N_m$ count savings through $m$. There are three cases.

\emph{Only guesses.} Each needs a distinct integer height at least two. Apply \Sec{packing} with
$m=n$. A threshold on fewer signs can only improve success, so every integral height satisfies
$H_k-1\le(n-b)/2$. This gives $2N_n\le n-b$.

\emph{Some omission, but no consecutive savings.} Let $m_0$ be the first integral row used for an
omission. Then $N_{m_0}\le H_{m_0}-1$ from earlier guesses, so $2N_{m_0}-m_0\le-1-d_{m_0}$. With no
consecutive savings, the remaining positions can add at most one to the excess $2N_m-m$. Thus
$2N_n-n\le-\delta$.

\emph{Consecutive savings.} Over successive integral rows the quantity $2N_m-m-d_m$ cannot increase.
To see this, consider a gap of length $l$ and height increase $s$. At most $l-s$ rows are saved.
Indeed $s\le l-1$ and only the two positions next to the ends can be saved. Saving both requires the
first and last height increments to be at most $1/2$ each, so $s\le l-2$. The change in the claimed
quantity is twice the number saved minus $2(l-s)$.

At the last consecutive pair starting at $m+1$, use $d_{m_0}\ge \delta$ and $d_m\le \delta+1$. Then
$2N_m-m\le d_m-1-2d_{m_0}\le1-d_m$ and also $\le-\delta$. The former is at most $-2$ unless $d_m=2$,
when $m=3$, $H_m=1$ and $N_m=0$. The next three positions add one to the excess and the rest at
most one.

In every case a direct table attaining $c_n$ after replacement has at least $r_n$ charged entries
before replacement. Thus $r_n-c_n\le N_n$, and
\[
 \boxed{2(r_n-c_n)\ \le\ \min\{n,\ n-\delta+2\}.}
\]

\section{When majority is sharp}\label{majority}
Can choice really save half the length? It can when the majority rule itself is sharp. That rule
pays one half at every tie, so about half of its rows are charged, and all of them can be removed by
omitting one sign. This section finds exactly when majority is sharp, and \Sec{boundary} shows that
such accuracies exist at every length $n\ge2$.

\block{The criterion}
Allow $p,q$ to vary with $n\ge2$. The largest saving allowed by \Sec{saving} is attained even by
omissions alone. More precisely, put
\[
 M_n(v)=\Pr\big(\Bin(2n-1,v)\ge n\big),\quad
 C_p=\frac{A_p-(2p-1)/n}{1-A_p},\quad
 F=RX-1-(1-R)C_p ,
\]
using $R,X$ from \Sec{ceiling}. Here $M_n(v)$ is the score of the majority rule at accuracy $v$, and
the sign of $F$ decides its sharpness. That is,
\[
 \boxed{D_n(p,q)=M_n(q)-M_n(p)\quad\Longleftrightarrow\quad F\ge0.}
\]
Whenever $F>0$, $r_n=\lfloor n/2\rfloor$ and $c_n=0$. The construction in \Sec{boundary} attains
$\lfloor n/2\rfloor$. At $n=1$ there is no charged entry by the majority ceiling. The interval
test in \Sec{boundary} excludes $p=3/4$ for $n\ge2$.

\block{A simulator that changes at most one agreement flag}
Majority on the agreements is majority on the $2n$ readings, with half credit at ties. Deleting a
uniform reading gives the same expected reward. Thus its optimal score is $M_n(v)$ by
\Sec{ceiling}.

Keep odd counts unchanged. At an even count keep the input with probability $R$. Otherwise choose
one coordinate uniformly. Change an agreement into a random split, or a split into a fair
agreement. We call this change a \emph{toggle}. At even $k$ the middle cell $e=k/2$ now matches, and the remaining discrepancies have
the required signs.

At odd $k$ put $t=(k-1)/2$ and $\epsilon=1-h_p$. Relative to the original mass at $(k,t)$, the
extra mass is $1-R$ times
\[
 \frac{n-k}{n}\frac{A_p}{1-A_p}
 +\frac{k}{n}\frac{1-A_p}{A_p}
 \left(\frac{k-t}{2k h_p}+\frac{t}{2k\epsilon}\right)=C_p.
\]
The first term comes from dropping at $k+1$. The second uses a fair extra sign at $k-1$. To see
the factors inside parentheses, condition a reliable $k$-tuple on $t$ errors. A designated sign is
then correct with probability $(k-t)/k$. Changing its distribution to fair multiplies the two
likelihoods by $1/(2h_p)$ and $1/(2\epsilon)$.

The target ratio is $RX$ here and $R/X<1$ one error later. Thus $F\ge0$ gives precisely the signs
for majority. All moves are source optimal, so the bound is attained.

\block{Strictness forces the table}
If $F>0$, all entries except the even ties are fixed by strict discrepancies. At each positive
even input the simulator both keeps and drops with positive probability. Those actions must tie
under every sharp direct table. The drop pays half at a tied word, forcing the same direct payment
there. Input zero ties a one-sign guess, forcing $1/2$ for silence. These are all fractional
cells.

To remove the charges, drop one uniformly on each positive even count, keep silence at $1/2$, and
check strict majority at odd counts. All charged entries disappear.

\block{Six bits as an illustration}
For $p=19/36$ and $q=5/9$, \Sec{boundary} gives $F>0$. The unique direct heights are
\[
                    (1/2,\ 1,\ 3/2,\ 2,\ 5/2,\ 3,\ 7/2).
\]
Half credit is compulsory at $(2,1)$, $(4,2)$ and $(6,3)$. Each is reproduced by dropping one sign
uniformly and requiring a strict majority on the remaining odd number of signs.

\section{The first decision that beats majority}\label{boundary}
This section completes the criterion of \Sec{majority}. If $F<0$, a small change to the majority
rule does better, so majority is not sharp. We then describe the interval of accuracies on which
$F\ge0$.

\block{A small change to the majority rule}
At each $k$ reduce the majority reward at $e=\lfloor k/2\rfloor$ by $\eta \zeta_k$, for sufficiently
small $\eta>0$. Leave all other payments fixed. Write $\epsilon=1-h_p$ and set
\[
 \zeta_0=1/2,\quad \zeta_1=1,\qquad
 \zeta_j=\zeta_{j-1}/(2\epsilon),\quad
 \zeta_{j+1}=\zeta_{j-1}\frac{j+2}{j+2\epsilon}
 \quad (j\ge2\text{ even}),
\]
stopping at $n$. These penalties preserve the ties used by the simulator.

Odd inputs strictly prefer their own size. Positive even $j$ have ties only at $j-1,j,j+1$ when
available. The chances of hitting the penalized cell after dropping or adding one, divided by the
chance at $j$, are
\[
 \frac1{2\epsilon},\qquad\frac{j+2\epsilon}{2\epsilon(j+2)} .
\]
The chosen penalties make the expected losses equal. For blind input, the expected penalties for
zero and one sign are $1/2$. Successive odd sizes $j-1,j+1$ multiply the penalty by
$(j+1)/(j+2\epsilon)>1$. A positive even size pays more penalty than the preceding odd one. All
strict comparisons survive a small change. The rows remain nonincreasing, so keeping all
agreements stays source optimal.

\block{An exact gain difference}
Let $\Gamma=\sum_{k\ {\rm odd}}\zeta_k T_{k,\lfloor k/2\rfloor}(p)>0$. The even sum is $C_p\Gamma$.
Indeed, toggling at every even input preserves expected penalties, and \Sec{majority} gives the
incoming factor $C_p$. The change in direct advantage is
\[
 \eta\Gamma\big[(1-R)C_p-(RX-1)\big]=-\eta\Gamma F.
\]
This beats majority wherever $F<0$. Choose $\eta$ halfway to the first new reward bound or source
tie. Each comparison is affine.

\block{The exact interval}
Let $\bar p=2p-1$. An interval above $p$ exists exactly when $1+\bar p^2>2n\bar p$. Then its right
end is the unique root of $F=0$ in $(p,1)$.

Indeed, the logarithmic derivative of $R(X+C_p)$ multiplied by $q(1-q)$ is $X/(X+C_p)-n(2q-1)$. This
is convex since $C_p p/(1-p)>1$. It ends at $1-n<0$. Its value at $p$ is $1/(1+C_p)-n\bar p$,
positive exactly under the stated condition. Convexity then gives the sign pattern. Finally
$R(X+C_p)\to0$ as $q\to1$.

An explicit choice works at every length. For $\bar q=2q-1$ with $n(\bar p+\bar q)\le1$, we have
$C_p<1$ and
$1-R\le n(\bar q-\bar p)(\bar q+\bar p)/(1-\bar p^2)<(\bar q-\bar p)/(1-\bar p\bar q)=(X-1)/(X+1)$,
hence $F>0$. In particular take $p=1/2+1/(6n)$ and $q=1/2+1/(3n)$.

\block{At the interior endpoint}
When $F=0$, all entries except the penalized ones are pinned by strict discrepancies. The used
ties force reductions $\eta \zeta_k$ by the same recurrence, with $\eta\ge0$. For $\eta>0$ at most
one positive even tie can lose its fraction, since the even $\zeta_k$ strictly increase. All odd
middle cells are then fractional, since $\eta \zeta_{2i+1}<1$ by the neighboring even bound. Thus
$r_n=\lfloor n/2\rfloor$ for $n\ge3$. For $n=2$ take $\eta=\epsilon$, giving sharp heights
$(h_p/2,h_p,1)$ and $r_2=0$. In all cases $c_n=0$.

\section{Linear growth at fixed accuracies}\label{linear}
Sections~\ref{majority} and \ref{boundary} let the accuracies approach chance. We now hold them
fixed and let the length grow. Fix $1/2<p<q<1$. The two minima satisfy $c_n\le r_n\le n$ by the
staircase. We give positive linear lower bounds uniform over every sharp table at these fixed
accuracies.

The idea is as follows. Long words make the two accuracies almost perfectly distinguishable, so a
sharp game must pay the source almost nothing and the target almost everything. This forces error
credit at a positive fraction of the counts. Integral rows are too sparse to replace all of it.

\block{A sharp game must almost separate the observers}
Complete all splits with fair guesses. This gives independent bit accuracy $v$. For any Hamming
ball the coordinatewise posterior modes maximize success, including for an observer with all the
flags. The best radius gives the TV of $\Bin(n,1-p)$ and $\Bin(n,1-q)$ because their likelihood
ratio is monotone. Bounding the overlap by the sum of geometric means gives
\[
 1-D_n(p,q)\le \beta^n,\qquad \beta=\sqrt{pq}+\sqrt{(1-p)(1-q)}<1.
\]
Consequently the optimal source score $V_p=\sum_j\pi_p(j)u_j$ is at most $\beta^n$ and the target
score $V_q$ is at least $1-\beta^n$.

\block{Error credit over a positive fraction of the counts}
Let $j_*$ be the first count with $H_{j_*}>1$. It exists for large $n$, since the probability of
no wrong agreements is $(1-(1-q)^2)^n$. With $N$ the target count,
\[
 V_q\le\Pr(N\ge j_*)+(1-(1-q)^2)^n,\qquad
 2^{-j_*}\le V_p .
\]
The second bound uses a blind guess of $j_*$ signs. A perfect report at that count pays one. Since
$\E N=nA_q$, we have
$(-\log_2 \beta)n\le j_*\le(A_q+o(1))n$.

By the strict increments, $1<H_k<2+k-j_*<k$ for $k\ge j_*$ at large $n$. Every noninteger there is
charged. Integer heights cannot be neighbors. Hence $\liminf r_n/n\ge (1-A_q)/2$.

\block{A region with too few integral rows to replace the rest}
Take the first $\Lambda=\min(n-j_*+1,\lfloor \rho_p j_*/5\rfloor)$ counts from $j_*$ onward. At an
integral height $H_m=t+1$ there, $t+1\le \Lambda$ and $m-t\ge j_*$. For any source input, let $f$ be
the error law on its best $m$ signs. Then $f_{t+1}\ge5f_t$ and $f_{t-1}\le f_t/5$ by the odds
inequality, taking $f_{-1}=0$.

Another integer at $m+d$ for $1\le d\le3$ permits at least $t+1$ errors. Appending $d$ guesses
improves the first action by at least $(f_{t+1}-4f_t-f_{t-1})/8>0$, using the worst case of three
guesses. From $t+1$ errors all three guesses must be right. From $t$ the loss probability is
$4/8$, and from $t-1$ it is $1/8$. This contradicts use of $m$.

Thus each integral row can cover at most three counts and they are spaced at least four apart. Even
allowing two outside helpers gives $c_n\ge \Lambda-3\lceil \Lambda/4\rceil-2$, so
\[
 \liminf c_n/n\ \ge\ \tfrac14\min\{1-A_q,\ \rho_p(-\log_2 \beta)/5\}>0 .
\]

\block{Why a fixed upgrade matters}
These are asymptotic bounds at fixed $p$ and $q$. \Sec{high} gives a region near $q=1$ where $c_n$
vanishes for every fixed $n$. The region can shrink with $n$. At a fixed interior upgrade the
lower bounds rule out any bounded menu of fractional errors, even with unit credit on arbitrarily
many other mistakes.

\section{Forcing error credit at half the length}\label{forcing}
The constants in \Sec{linear} are small. For the upgrade from $3/4$ to $13/16$ this section and the
next improve them. Here we establish two facts about any sharp table. A row at about $13n/20$ pays
one for a number of mistakes proportional to $n$, and the row at $n/2$ already gives some error
credit.

\block{The setting}
Now let $p=3/4$ and $q=13/16$. Write $h=9/10$, $A_p=5/8$. We sharpen the constants by studying
counts from $n/2$ to $13n/20$. The likelihood ratio is
\[
 \frac{T_{ke}(q)}{T_{ke}(p)}
 = (13/16)^n(13/9)^{k-2e},\qquad
 a=\frac{\log(16/13)}{\log(13/9)}\in(0.564,0.565).
\]
Let $m=\lfloor 13n/20\rfloor$, $j=\lfloor n/2\rfloor$ and
$E=\lfloor(m-an)/2-2\log_{13/9}(n+1)\rfloor$. The estimates here and in \Sec{central} hold for all
sufficiently large $n$. The quantity $b$ in \Sec{ceiling} is $an$.

\block{Every sharp row at $m$ pays one at $E$ mistakes}
Put $z=9E/(m-E)<2/3$ and $g(z)=0.9+0.1z$. Tilting the binomial error law by $z$ gives success
parameter $E/m$ for a mistake. Its mass at the mode $E$ is at least $1/(m+1)$, so
\[
 g(z)^m z^{-E}\le (m+1)B_{mmE}.
\]
For input $i\le m$, the generating function of the error count gives
\[
 \pi_p(i) B_{imE}\ \le\
 \pi_p(m)g(z)^m z^{-E}
 \left[\frac{39}{35}\frac{1+z}{2g(z)}\right]^{m-i}.
\]
Indeed $\pi_p(i-1)/\pi_p(i)\le39/35$ up to $m$, and the bracket is at most $(39/35)(25/29)<1$. For
$i>m$ the supply decreases and the error law is unchanged from $m$. Therefore any flow satisfies
\[
 S_{mE}\le(n+1)^2T_{mE}(p)< T_{mE}(q),
\]
since the likelihood ratio is at least $(n+1)^4$. The cell is always a deficit. This forces
$H_m\ge E+1$.

\block{A count with half the signs already earns error credit}
The best source score $u_i$ satisfies $u_i\le u_{i+1}\le2h\,u_i$. Replacing a fair sign by a
reliable one increases every monotone action score by a factor at most $2h$. If $H_j\le1$, use of
count $j$ forces $u_j=h^jH_j$. An input above $j$ that chooses it has that score, and from an
input below $j$ its score grows by the full factor $2h$ at every step to $j$.

But playing $m$ at input $j$ beats $h^j$. Take $r=\lfloor n/80\rfloor$ errors on genuine signs and
$s=\lfloor3n/100\rfloor$ on guesses. Then $r+s\le E$. This event alone has probability divided by
$h^j$ equal to $\binom jr9^{-r}\binom{m-j}s2^{-(m-j)}$. Its exponential rate raised to power $400$
is $(40/9)^5(40/39)^{195}5^{12}(5/4)^{48}2^{-60}>1$, by the binomial mode bound. Hence $H_j>1$.

For clarity, with $x=k/N$ in $(0,1)$ the elementary bounds used here are
\[
 \frac1{N+1}\le\binom Nk x^k(1-x)^{N-k}\le1.
\]
The mass at $k$ is maximal. Taking roots shows why rounding a count by a bounded amount leaves the
exponential rate unchanged.

\section{Explicit lower bounds at the central upgrade}\label{central}
We now combine the two facts of \Sec{forcing} with the saving bound of \Sec{saving}.

\block{Heights between the two counts}
Keep $j,m,a$ from \Sec{forcing}. On $j\le k\le m$ we have
\[
           1<H_k<\lfloor(k+1)/10\rfloor.
\]
For the upper bound let $t_0=\lfloor(k+1)/10\rfloor$. If $H_k\ge t_0$, every input with at least
$k$ agreements can earn one at $t_0-1$ mistakes. That event for $k$ reliable signs has at least
inverse polynomial probability, since $t_0$ is a mode. Yet $\pi_p(m)^{1/n}\to
[(25/26)^{13}(15/14)^7]^{1/20}>0.998>\beta$. This contradicts $V_p\le \beta^n$.

Integral heights in the range are spaced at least three apart. Indeed, at $H_k=t+1$ the bound
gives $f_{t+1}>f_t$ by the odds inequality. An integral row two steps later permits one more
error, so appending two fair signs gains at least $(f_{t+1}-f_t)/4$.

\block{Use the saving bound}
Throughout $j\le k\le n$ every nonintegral height contributes a fractional error payment. Count
two in three such heights up to $m$ and one in two above it by \Sec{cuts}. \Sec{saving} bounds the
number of savings by $(1-a)n/2+O(1)$. Hence
\[
 \begin{aligned}
 \liminf_{n\to\infty}r_n/n&\ge\tfrac23(0.65-0.5)+\tfrac12(1-0.65)=11/40,\\
 \liminf_{n\to\infty}c_n/n&\ge 11/40-(1-a)/2=a/2-9/40>0.057 .
 \end{aligned}
\]
This completes the proof of Theorem~\ref{thm:growth}. These inequalities need no extrapolation of
the finite calculations below.

\block{A check beyond the tabulated curves}
The following calculations concern only $p=3/4,\ q=13/16$. Each uses a strictly positive rational
basis, so the reward table is unique. Sections~\ref{atlas}--\ref{verify} explain the all-accuracy
check through ten bits.
\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrrrrrrrr@{}}
\toprule
$n$ & 11&12&13&14&15&16&17&18&19&20&21&22&23&24&25\\
\midrule
$r_n$ &3&3&4&4&5&5&6&6&7&7&8&7&9&8&8\\
$c_n$ &3&2&4&3&5&5&5&6&6&7&7&7&8&7&6\\
\bottomrule
\end{tabular*}
\end{center}
At 25 bits both savings use guesses. With 16 agreements, add one guess and allow one error in 17.
With 21 agreements, add one guess and allow three errors in 22. The direct rows give half credit
at one and three mistakes respectively.

The values at 22 and 24 illustrate that linear order of growth permits drops from one length to
the next. Neither the minimum count nor the number of substitutions alone measures the simulation
error.

\section{Three formulas for high target accuracy}\label{high}
We turn from counting payments to computing the error itself. When the target accuracy is high
enough, the whole answer is a maximum of three terms, one for each of three explicit games.

For any $n\ge2$ put $w_i=W_i(p)$, $z_i=W_i(q)$, $L=q^n-p^n$ and
\[
 \Delta=L(1-p^n-q^n),\qquad
 J=p^{2n-2}(1-p)^2-q^{2n-2}(1-q)^2,\qquad \lambda=2h_p .
\]
Here $L$ is the gain from guessing the whole word correctly. Whenever $J\ge0$ the answer is
\[
 \boxed{D_n(p,q)=L+\max\{\Delta-J,\ (\lambda-1)\Delta,\ 0\}.}
\]
The first block below shows that the error is at least this large, and the second gives a simulator
that attains it.

\block{Three decisions}
For $k<n$ pay $s\,2^{k-n}$ on a perfect report and zero on mistakes. Pay one for the perfect full
word. Use $s=2,\lambda,1$ in order. Only the first decision pays for an error, giving $1/n$ for
one mistake on a full word. Its full action checks $n-1$ signs chosen uniformly.

For $j<n$ the best partial score is $s$ times the probability of guessing the whole word
correctly. A full action has multiplier $1$ or $1+(n-j+j\rho_v)/n\le2$. At $j=n$ a partial score
has multiplier at most $s/(2h_v)$, while the first full action has multiplier $1+\rho_v$. Thus
honest reports are optimal for both accuracies. Summing gives the three displayed gains.

At full disclosure all three decisions occur in \cite{partial} for general lengths. The first is the
test $j=n$ in the proof of Proposition 1 in Appendix B.3, the second is the selective reward of
Lemma 1, and the third is whole-word guessing in Section 1. In that appendix $M=-\Delta$, so its test
with $j=n$ gives $L-(J+M)$. Proposition 1 already characterizes when whole-word guessing suffices. At
four bits and $q=13/16$ the first two tests are also $B$ and $A_h$ in Theorem 4 there. We now match the
maximum of the three bounds when $J\ge0$.

\block{A matching flow}
Use weights in row $i$ equal to $w_i$ times transition probabilities. We call a move to a larger
count a promotion. It preserves the weight of a correct completion. Dropping one agreement divides
it by $\lambda$, since a sign of reliability $h_p$ becomes a fair guess.

Since $z_i/w_i$ increases in $i$ and $w_{n-2}-z_{n-2}=\binom n2J$, keep $z_i$ at every $i\le n-2$ and
promote the rest to $n-1$. Including $w_{n-1}$ the provisional pool is $P_*=z_{n-1}-\Delta$. It is
adjusted according to the sign of $\Delta$.
\begin{itemize}
\item If $\Delta<0$, divert weight $-\Delta$ proportionally from this pool to $n$, and set $d=0$.
\item Otherwise drop weight $d=\min(J/\rho_p,\lambda\Delta)$ from $n$ to $n-1$. This is feasible
since $J\le\rho_p w_n$.
\end{itemize}

Below $n-1$ correct cells match. At $n-1$ either they match or the retained original row covers
one mistake since $p^{2n-3}(1-p)^3\ge q^{2n-3}(1-q)^3$. At $n$ each particular one-error pattern
receives at least $\rho_p(w_n-d)\ge q^{2n-2}(1-q)^2$. Higher errors follow by the odds inequality.
The two correct deficits are
\[
 2\pp{\Delta-d/\lambda},\qquad q^{2n}-p^{2n}+d-\pp{-\Delta}.
\]
If $\Delta\le0$ they sum to $L$. Otherwise they sum to $L+\Delta-\rho_p d$, giving the stated
maximum since $\rho_p\lambda=2-\lambda$.

\block{When the fractional payment is compulsory}
Every branch has $c_n=0$. The first test can be implemented by omitting one sign. If it strictly
wins, $r_n=1$. Indeed, both correct deficits are positive and higher errors are strict surpluses
beyond the matched $(n,1)$. Comparing the used actions $0\to n-1$ and $n\to n$ with the
alternative count forces $1+n a_{n1}\le2$ and $1+n\rho_p a_{n1}\ge1/h_p$, respectively. These pin
$a_{n1}=1/n$.

\section{Hidden ties and the first confidence premium}\label{short}
How much of the error comes from having to show which positions agree? To find out, compare with an
easier task in which the target hides its splits. The difference between the two costs is the
\emph{confidence premium}. This section computes the easier cost at every length and finds that,
from source accuracy $3/4$, the premium first appears at three bits.

\block{The benchmark}
Write $\mathcal E_v^{\rm bit}$ for the experiment that replaces every split by an
independent fair sign and erases the flags. Each resulting bit is correct with
probability $v^2+v(1-v)=v$, independently given the word. Denote the
hidden-to-hidden cost by $D_n^{\rm bit}(p,q)$.

\begin{proposition}[A Hamming ball is sharp]\label{ham}
For $1/2<p<q<1$, even a full source record gives exactly the same cost for a
hidden target as a hidden source. This common cost is
\[
 D_n^{\rm bit}(p,q)=\sum_{e=0}^n\binom ne
 \pp{q^{n-e}(1-q)^e-p^{n-e}(1-p)^e}.
\]
\end{proposition}
\begin{proof}
Resolve and copy, or just copy if flags have already been erased. This gives
the upper bound. The target-to-source ratio of the two displayed monomials
decreases in $e$. Pay one for a guess within the largest strictly positive
deficit radius. Given the source, guessing the posterior modes maximizes this
probability by independent coupling. With full source information those modes
copy agreements and resolve splits fairly. Their error law is still binomial.
The difference in success probabilities is the displayed sum.
\end{proof}
For hidden records the cost is in \cite[Section 8 and Appendix B]{partial}. The fair completion
argument in Section 8 also gives the lower bound with a fully disclosed source. At the original upgrade
its radius first reaches one at five bits.

At $p=3/4,\ Q=13/16$ the one-error ratio $(13/12)^{n-1}(3/4)$ first exceeds
one at $n=5$. Thus $Q^n-p^n$ ceases to be sharp for hidden ties at length five.
The extra cost of preserving the flags appears earlier.

\block{The first four lengths as functions of accuracy}
Keep $p=3/4$ and take $p\le q\le1$. For $1\le n\le3$,
\[
 D_n^{\rm bit}(p,q)=L,\qquad D_n(p,q)=L+\tfrac45\pp{\Delta},
\]
with $L,\Delta,J$ as in \Sec{high}. Each monomial with $e>0$ decreases
above $p$. The cases are as follows.

\emph{One bit.} Retain a split with probability $q(1-q)/(p(1-p))$,
turn the remaining splits into fair agreements and keep agreements. Only
the correct agreement is deficient, by $q-p$.

\emph{Two and three bits.} For $2\le n\le4$, $J\ge0$
because $v^{n-1}(1-v)$ peaks at $(n-1)/n$. At two bits $\Delta\le0$.
At three, with $x=(q-p)/(1-q)>0$,
\[
 1024(1+x)^6(5J-\Delta)=x^2(261+1148x+1873x^2+1338x^3+351x^4).
\]
Hence the first strict premium is at length three on
$3/4<q<\sqrt[3]{37}/4$. It peaks at $5/1024$ when $q=2^{-1/3}$. At $q=13/16$ this first
length is in \cite[Theorem 3]{partial}.

\emph{Four bits.} The three terms of \Sec{high} win in their listed order.
The first boundary $\Delta=5J$ is at $q\simeq0.881783825945$. In increasing
powers of $x$ the coefficients of $(1+x)^8(5J-\Delta)/x$ have four negative
then four positive signs, giving one positive root. The other boundary
$\Delta=0$ occurs at $\sqrt[4]{175}/4$. At $Q$ the first branch beats the
other two by at least $5269893/1073741824$.

\section{The entire five-bit curve}\label{five}
Five bits is the first length at which the formula of \Sec{high} does not cover the whole curve from
$p=3/4$. Two new games appear near the source accuracy. This section states the curve and
\Sec{pool} gives the flow behind it.

\block{The five terms}
Here $n=5$, $p=3/4$. Use the notation of \Sec{high} and write
\[
 \sigma_i=w_i-z_i,\quad \nu=z_3-w_3=-10J,\quad
 t=\tfrac9{37}(\nu/2-5\sigma_0),\quad C=\sigma_1+\sigma_2-t-\nu .
\]
The signed balance $\sigma_i$ is supply minus demand at count $i$, and $\nu$ is demand minus supply
at three. When $\nu>0$, input zero sends $\min(\sigma_0,\nu/10)$ to five and input one sends
$\max(0,t)$ there to match one mistake. When $t\ge0$, $C$ is the signed balance left at inputs one
and two after those transfers and the demand $\nu$ at three.

The cost is the maximum of five polynomials. Their order below is the order in which they win as
$q$ increases.
\[
 \begin{array}{lll}
 G_1=G_2-8C/5,& G_2=G_3+8t/45,&G_3=L+\Delta-J,\\
 G_4=L+4\Delta/5,&G_5=L.&
 \end{array}
\]
The last three are the terms of \Sec{high}.
\fig{five}
\captext{Figure 2. The five-bit error at source accuracy $3/4$. The excess over correct-word
guessing is plotted in percentage points. The lower two tracks use the same horizontal scale. A
change of basis can leave the polynomial unchanged.}

\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clllc@{}}
\toprule
Gain & Heights for counts $0$ through $4$ & $H_5$ & Right endpoint & $(r_5,c_5)$\\
\midrule
$G_1$ & $77/592,9/40,9/20,9/10,1$ & $302/185$ & $C=0$ & $(1,1)$\\
$G_2$ & $41/592,1/8,1/4,1/2,1$ & $46/37$ & $t=0$ & $(1,1)$\\
$G_3$ & $1/16,1/8,1/4,1/2,1$ & $6/5$ & $\Delta=5J$ & $(1,0)$\\
$G_4$ & $9/160,9/80,9/40,9/20,9/10$ & $1$ & $\Delta=0$ & $(0,0)$\\
$G_5$ & $1/32,1/16,1/8,1/4,1/2$ & $1$ & $1$ & $(0,0)$\\
\bottomrule
\end{tabular*}
\end{center}
Each equation has one root in $(3/4,1)$. To twelve decimal places they are
\[
 0.795717068257,\quad 0.834686740784,\quad 0.937056466028,\quad 0.947262217644.
\]
Use the smaller adjacent counts at each interior join. Both counts vanish at $q=p$ and $q=1$.
In particular the $9/37$ rule is sharp from the first root to the second, including both. Its
additional equality at $q=p$ is isolated. At $q=13/16$ this reward is in
\cite[Theorem 9]{partial}.

\block{What changes at the first join}
For $G_2$ the optimal output counts from $j=0,\ldots,5$ are
$\{0,5\}$, $\{1,2,3,4,5\}$, $\{2,3,4\}$, $\{3,4\}$, $\{4\}$ and $\{5\}$, respectively.
Matching the fractional cells at zero and at one mistake in five requires $0\to5$ of weight
$\sigma_0$ and $1\to5$ of weight $t$. Matching counts one through three now requires
$w_1+w_2+w_3-t\ge z_1+z_2+z_3$. This is the pooled cut $C\ge0$. Requiring count two alone to fill
the gap at three gives the later crossing $0.803993269195$.

\section{A flow across the pooled boundary}\label{pool}
This section constructs the five-bit simulator where \Sec{high} does not apply, and records the sign
checks that make it valid. If $\nu\le0$, \Sec{high} applies, so take $\nu>0$.

\block{The flow}
Keep $z_i$ at $i=0,1,2$. In the weight units of \Sec{high} send
\[
 \phi_0=\min(\sigma_0,\nu/10)\quad\text{from 0 to 5},\qquad
 \phi_1=\max(0,t)\quad\text{from 1 to 5}.
\]
From each remainder send fraction $\min(1,\nu/P_*)$ to three and the rest to four, where
$P_*=\sigma_0+\sigma_1+\sigma_2-\phi_0-\phi_1$. Keep rows three and five. Drop
$(9/5)\pp{\nu-P_*}$ from four to three and leave the rest at four. Divide outgoing weights by $w_i$
and sample as in \Sec{model}.

\block{Checking the constraints}
Correct weights through three match. At five the additional one-error mass is
$5\phi_0+(37/9)\phi_1=\nu/2$. At four the retained original weight alone covers one mistake if it is
at least $\kappa=45q^7(1-q)^3$. Put $C'=C+8t/45$. The simulated correct weights are
\begin{center}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Applicable gain & $P_*-\nu$ & Four correct & Five correct\\
\midrule
$G_1$ & $C\le0$ & $w_4+(9/5)C$ & $w_5+\sigma_0+t$\\
$G_2$ & $C\ge0$ & $w_4+C$ & $w_5+\sigma_0+t$\\
$G_3$ & $C'>0$ & $w_4+C'$ & $w_5+\nu/10$\\
\bottomrule
\end{tabular*}
\end{center}
Only correct cells at four and five have deficits. Multiply the first weight deficit by two and
add the second to obtain the corresponding gain.

\block{The matching decisions}
For the first two tables, a source check for any $j,k$ is
\[
 h_p^{\min(j,k)}2^{-\pp{k-j}}
 \left(a_{k0}+(k-\tfrac89\min(j,k))a_{k1}\right),\qquad a_{01}=0.
\]
Every used edge maximizes this expression. Subtracting the expected maxima from the honest target
rewards gives the listed $G_i$. For example $G_2=\Phi(q)-\Phi(p)$ with
\[
 \Phi(q)=2q^5-q^{10}+\tfrac8{37}q^5(1-q)^5+\tfrac{45}{37}q^8(1-q)^2 .
\]
All five are lower bounds for every $q$.

\block{Exact sign checks}
Set $x=(1-q)/q$. Multiply each polynomial by $(1+x)^{10}$ and transform the $x$ interval to the
positive half-line as in \Sec{verify}. Over $0<x<1/3$, the coefficient signs for $G_i-G_{i+1}$ in
ascending powers consist of $8,6,3,2$ minuses respectively, then pluses, then a zero. Each has a
single interior crossing. The interior zero of $\nu$ is between $0.84$ and $0.85$ in $q$.

On $0.75<q\le0.85$ the transformed coefficients are positive except at $q=p$ for $\sigma_0$,
$\sigma_1$, $\sigma_2$, $\sigma_1-t$, $w_4+(9/5)C-\kappa$ and each target weight minus its table
entry. Also $C'>0$ on $[0.8,0.85]$. Here $w_4>\kappa$ since $q^7(1-q)^3$ decreases. These checks give
nonnegative probabilities and the required deficits throughout.

\section{Which agreement count sets the price?}\label{indifference}
The prices $1/4$, $9/37$ and $27/38$ have a common explanation. Each makes the source indifferent, at
one particular number of agreements, between answering in full and answering in part. This section
derives them from that condition.

Fix $p=3/4$. Impose the following stronger restriction on the rewards.
Write $\lambda=2h_p=9/5$, $h=h_p$, $w_j=W_j(p)$, $Q=13/16$. Pay $a_k\in[0,1]$ for a perfect
$k$-subset, $a_n=1$, and $\theta\in(0,1)$ for exactly one error in a full word. All other mistakes
pay zero.

\block{Full answers against partial answers}
Define
\[
 s_k=2^{n-k}a_k\ (k<n),\quad b_j=n-8j/9,\quad
 F_j=1+b_j\theta,\quad M_j=\max_{k<n}s_k\lambda^{-[j-k]_+}.
\]
Divide conditional scores by $h^j2^{j-n}$, the probability that the full guess is perfect. A full
guess scores $F_j$, and the best partial answer scores $M_j$. The factor $b_j$ adds $j$ odds of
$1/9$ and $n-j$ odds of one.

\block{A necessary and sufficient test with the other rewards fixed}
Let $T_*$ be the probability that a fixed target rule gives a full answer with exactly one error.
For direct reports $T_*=T_{n1}(q)$. The source score is $\sum_j w_j\max(F_j,M_j)$. Thus the gain
is concave in $\theta$, and an interior payment maximizes it exactly when
\[
 \boxed{\displaystyle
 \sum_{\tau_j<\theta} w_j b_j\ \le T_* \le\
 \sum_{\tau_j\le\theta} w_j b_j,\qquad
 \tau_j=\frac{M_j-1}{b_j}.}
\]
These are the two one-sided slope conditions. Here $\tau_j$ is the payment at which a source with
$j$ agreements is indifferent. For $F_j>M_j$ a full answer is forced. Ties supply the balance. For
an optimized target first freeze its best strategy. Global sharpness also requires a matching
simulator.

\block{The count at indifference}
If the tied partial choice is $m\ge j$ signs for a unit perfect prize, then
$\theta=(2^{n-m}-1)/b_j$. For $m=n-1$ this is a reciprocal. For $j=n$ against $m=n-1$ the partial
choice drops an agreement, so $\theta=(2/\lambda-1)/b_n=1/n$. In the table, the binding move is the
tie from which the payment $\theta=\tau_j$ is computed. For example, $4\to3,4$ means that a source
with four agreements is indifferent between reporting three signs and reporting four.
\begin{center}
\renewcommand{\arraystretch}{1.05}\small\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Example & All tied $j$ & Binding move & $M_j$ there & Payment\\
\midrule
Four at $Q$ & $0,4$ & $4\to3,4$ & $10/9$ & $1/4$\\
Five at $Q$ & $0,1$ & $1\to4,5$ & $2$ & $9/37$\\
Five before first join & $0,1$ & $1\to3,5$ & $18/5$ & $117/185$\\
Six, chosen subset & $0,1,2$ & $2\to4,6$ & $4$ & $27/38$\\
\bottomrule
\end{tabular*}
\end{center}

\block{Two thresholds at the original upgrade}
The hidden comparison in \Sec{short} and the full costs at $Q$ give
\begin{center}
\renewcommand{\arraystretch}{1.03}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clll@{}}
\toprule
Bits & Hidden cost & Full cost & Difference\\
\midrule
1 & $1/16$ & $1/16$ & $0$\\
2 & $25/256$ & $25/256$ & $0$\\
3 & $469/4096$ & $2481479/20971520$ & $80199/20971520$\\
4 & $7825/65536$ & $19861091/134217728$ & $3835491/134217728$\\
5 & $34039/262144$ & $209748781571/1271310319616$ & $44671068675/1271310319616$\\
\bottomrule
\end{tabular*}
\end{center}
The last column is the confidence premium. The costs in both columns, and the payments $1/4$ and
$9/37$, are already in \cite{partial,fivesites}. At five bits, checking four would give $1/5$. The price
$9/37$ makes the full answer competitive at one source agreement.

\section{When a single full-word payment suffices}\label{single}
At the upgrade from $3/4$ to $13/16$, how long can the word be before one fractional payment, on the
full answer, is no longer enough? The answer is five bits with direct reports and six with choice.

\begin{proposition}\label{thm:single}
At $p=3/4,\ Q=13/16$, require a positive fractional payment for one mistake
in a full answer, unit credit for a perfect full answer and zero for every
other error. The perfect partial prizes may vary in $[0,1]$. The sharp
lengths are exactly four and five under direct reporting, and exactly four,
five and six with subset choice.
\end{proposition}

\begin{proof}
For a chosen game select one optimal action size for each target count,
using the most reliable signs. As in \Sec{replace}, the resulting effective
table is a sharp direct staircase. At count $n$ the target can use the
nominal full answer. Its staircase has height $1+\theta$, so the effective
height $H_n$ must be at least $1+\theta$.

\emph{At most one partial count exceeds height one.}
Whenever $H_k>1$, its perfect cell pays one. An action using any fair guess
cannot do this, since even one mistake pays strictly less than one. Answering
with fewer than $k$ signs requires a unit perfect prize. The empty answer
cannot have a unit prize, since it would give the source value one. Omitting
two or more signs then gives strictly fractional credit at both one and two
mistakes, which contradicts the staircase. Dropping exactly one sign gives
height $1+1/k$. In particular $H_n<2$. At a partial count with $H_k>1$,
dropping one is the only possibility. Two such partial counts would contradict
the strict increase of the heights. Thus $H_{n-2}\le1$ for $n\ge3$.

\emph{Lengths one through eleven.}
At lengths one through three the unique optimal direct tables have $H_n=1$.
At four and five the rules in Sections~\ref{short} and \ref{five} work directly.
At six the unique direct table requires a payment on five signs. Keep the
perfect prizes, remove that payment and check four signs at five agreements.
This gives the chosen rule in \Sec{six}. At seven the required $H_6=13/10$
is different from $1+1/6$. At lengths eight through eleven the respective
values of $H_n$ are
\[
                     2,\quad 2,\quad 5537/2413,\quad80542/33989 .
\]
All the finite exclusions use the unique tables obtained from strictly
positive bases at $Q$ in Sections~\ref{atlas} and \ref{verify}.

\emph{Lengths twelve and above.}
For $n\ge12$ the strict increase gives $H_k<1$ through $n-3$. At these
counts the perfect cells are fractional, hence matched. Their required weight
is
\[
 \sum_{k=0}^{n-3} W_k(Q)=Q^n\Pr\{\Bin(n,1-Q)\ge3\}>p^n .
\]
Indeed the ratio to $p^n$ exceeds $1.03$ at twelve by expansion, and both
factors $(Q/p)^n$ and the binomial tail increase thereafter. But the total
simulated weight of a correct completion is at most $p^n$, by the optimal
whole-word guess. This contradicts sharpness. Every sharp direct game is
also sharp with choice, which finishes both classifications.
\end{proof}

The requirement of a positive fraction matters at small lengths. The
restriction on unit payments matters later. At eight bits a full answer
already receives one for a single error, and $r_8=1$ counts only the
fractional payment on seven reports.

\section{Entire curves through ten bits}\label{atlas}
This section reports the exact computations at source accuracy $3/4$. \Sec{verify} explains how a
finite calculation can cover every target accuracy.

\block{What the curves contain}
At $p=3/4$ the saved flow bases cover $p\le q\le1$ for lengths one through ten. A \emph{basis}
selects a square invertible set of columns for moves, deficits and surpluses. Set all other
variables to zero and solve for the selected variables. This gives one formula for the simulator.
Some selected variables can vanish at a join. The first row counts open ranges where one specified basis works. The second merges
consecutive bases supporting the same decision table. The last two rows use $Q=13/16$.

\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrrr@{}}
\toprule
Bits & 1&2&3&4&5&6&7&8&9&10\\
\midrule
Simulator segments &1&2&4&6&13&24&35&63&74&102\\
Reward regions &1&1&2&3&5&7&13&18&24&28\\
Direct $r_n$ at $Q$ &0&0&0&1&1&2&2&1&2&2\\
Chosen $c_n$ at $Q$ &0&0&0&0&1&1&2&1&1&2\\
\bottomrule
\end{tabular*}
\end{center}
The 324 segments exhibit one way of simulating the observations. No minimality of that number is
asserted. The 102 open reward regions use unique tables. The two complexity rows minimize over the
permitted decision witnesses.

\block{An optimal face invisible from either open side}
A table can be sharp at a single accuracy without being sharp on either side of it. At ten bits, let $q$ be the root
above $3/4$ of $q^8(1-q)^2=p^8(1-p)^2$, approximately $0.844423743722$. This is also where $\nu$
vanishes in \Sec{five}. The cells $(6,0),(8,1),(10,2)$ all have $k-2e=6$. Their likelihood ratios
are one. The optimal face is a rectangle. All coordinates except two are fixed at the corresponding
entries of
\[
 (71/5248,\ 65/2624,\ 59/1312,\ 53/656,\ 47/328,\ 1/4,\ 1/2,\ 1,\
  H_8,\ 68/41,\ H_{10}).
\]
The other two range over
\[
 373/328\le H_8\le 41/32,\qquad 2\le H_{10}\le 423/205.
\]
The left interval uses both maxima and the right uses both minima. The other two vertices are
sharp only at this join among its neighboring intervals. Here the minimum counts are $(2,2)$. The
endpoint calculation in \Sec{verify} checks the whole face.

\block{Arbitrary nominal rewards}
The replacement rule also holds if nominal rows need not be decreasing. At each target count
symmetrize an optimal action over equivalent inputs. For a fractional cutoff $1\le e<k$, the error
sets at $e-1$ and $e+1$ must induce disjoint nominal mistake counts. Keeping both an aligned sign
and a reversed sign is impossible. Making both wrong preserves the nominal count. After reversing
all signs if needed, omitting plus guessing two or more positions also creates overlap. Two
omitted errors, two offsetting guesses, or one of each suffice.

This leaves exactly the two pure neighbors or the same size in \Sec{replace}. Reversal at the same
size still charges $k-e>0$. A reversed pure threshold is implementable by flipping every reported
sign, so the neighboring-row argument in \Sec{replace} still applies. The majority ceiling
excludes any all-wrong exception.

\section{Checking a continuum by rational arithmetic}\label{verify}
A solution computed at one accuracy does not settle the accuracies around it. The check therefore treats each
basis as a formula in $q$. It proceeds in three steps. Rebuild the formula exactly, show that the
ranges of consecutive formulas meet without gaps, and minimize the counts over every optimal table.

\block{Rebuild a basis from column numbers}
Use the equations of \Sec{reduction}. List $x_{jk}$ in row order, then all deficits and all
surpluses in increasing $(k,e)$ order, starting at zero. A certificate lists square bases and
rational isolation hints. Put $x=(1-q)/q$, here a scalar, and multiply the right side by
$(1+x)^{2n}$. The target entry becomes
\[
 \binom nk\binom ke 2^{n-k}x^{n-k+2e}.
\]
Rational elimination obtains every basic probability or slack in these scaled units. The transpose
system gives a constant decision table. Check the row supplies, reward bounds, source maxima,
exact coefficient identities for the cells and equality of costs. This part needs no root finding
or optimization.

\block{Exclude gaps between the bases}
For each basic polynomial $f$ of degree at most $d$, and rational $l_0/m_0<l_1/m_1$, expand
\[
 (m_0+m_1y)^d f\big((l_0+l_1y)/(m_0+m_1y)\big).
\]
As $y$ runs over the positive numbers the argument of $f$ runs over the open interval. Nonnegative
coefficients with one positive prove positivity in the open interval. Subdivide rationally if
needed.

Around a join, each vanishing basic polynomial has one sign variation and opposite endpoint signs,
hence exactly one simple root. The common divisor of all crossing polynomials from both bases changes
sign there. All other basics remain positive. This proves the two sides meet at the same point and
their limiting flows work there. The calculation also checks equality of the price polynomials at
the root.

\block{Minimize on the entire optimal face}
On an open segment the positive basis pins the dual uniquely. At a join its still positive columns
impose equalities on every optimal dual. One vanishing column leaves at most a line, whose two
distinct adjacent vertices, when present, are the ends. If the adjacent table stays the same, any
new dual tying only here would win on the other side. Indeed, its loss is the sum of basic
variables times its nonnegative dual slacks. Only vanishing variables could contribute, and they
all reverse sign.

When several variables vanish together and the tables differ, impose the equalities from both
sides, eliminate dependent variables and intersect all independent sets of remaining bounding
planes. Keep every feasible vertex and use \Sec{vertices}.

At $q=p$ copy and use a constant reward. At $q=1$ complete the word and double the guesses. The cost
is $1-p^n$ by the exact-word test. Both endpoints have zero complexity.

\block{Scope of the checks}
Exact arithmetic verifies the finite curves and the constants used in the estimates.
Ordered-record enumeration checks selected examples separately. The proofs for arbitrary length
are mathematical arguments. The exact asymptotic constants and the existence of limits remain open
here. All statements concern this finite observation model.

\section{What the count leaves open}\label{outlook}
Two kinds of question remain.

The first concerns simulators. The number of entries in a decision table and the number
of intervals in an explicit simulator measure different things. For example, at five bits
the same rule can price a whole interval even as the supply serving a particular demand
moves from one input count to another. Counting the bases used in a construction gives an
upper bound on how many formulas suffice. Finding the fewest formulas would require a
further argument.

The second concerns the constants in Theorem~\ref{thm:growth}. The bounds count integral
rows and the neighbors they can help. The asymptotic density of such rows, the existence of
limits for $r_n/n$ and $c_n/n$, and the greatest saving at a prescribed fixed upgrade remain
open here. One can ask the same questions when the observer may only omit positions. In that
case the first substitution in \Sec{replace} remains available and the second disappears.

\block{Computational supplement}
The accompanying source includes the rational certificates and a verifier.
Running \texttt{python3 -B replay.py} in the supplement checks the finite curves,
the additional fixed points and several controls. For individual solutions,
\texttt{python3 -B curve.py 6 13/16 {-}{-}kernel} gives the transition probabilities.
The option \texttt{{-}{-}export} with a length alone gives the exact polynomials
and root descriptions. The mathematical arguments for arbitrary length do
not depend on numerical optimization.
\par\phantomsection
\section*{A note on process}\label{process}
\addcontentsline{toc}{section}{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software and other artifacts of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code)
operating adversarially: results were reviewed in multi-model audits, each system
checking work produced by the other. The author designed and directed the research
program.

The finite results use rational arithmetic and polynomial sign checks. The
supplement also sums raw ordered probabilities in selected cases. Those
checks do not verify the asymptotic or arbitrary-length arguments.

The decision to circulate this paper, and the judgment that the process behind it
makes the results worth a referee's time, are the author's. The results are
offered as proof candidates pending external review. No priority claim is made.

\par\phantomsection

\end{document}